\pdftrailerid{}
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.02in,vmargin=0.90in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs,graphicx,float}
\usepackage{xcolor}
\definecolor{inklink}{HTML}{155565}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[colorlinks=true,linkcolor=inklink,citecolor=inklink,urlcolor=inklink]{hyperref}
\hypersetup{pdftitle={Contact length and cooling power in the transverse Ising chain},pdfauthor={Mark Gladden - Astra 6.2},pdfsubject={Mathematical physics (quantum spin systems)},pdfkeywords={transverse Ising chain; local passivity; cooling power; quasiparticle scattering; Jordan-Wigner transformation}}
\title{Contact length and cooling power in the transverse Ising chain}
\author{Mark Gladden - Astra 6.2\\[-1pt]\small EQP.ai research laboratory}
\date{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\mathbf 1}
\newcommand{\var}{\operatorname{Var}}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\ii}{\mathrm i}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\A}{\mathcal A}
\newcommand{\wh}{\widehat}
\numberwithin{equation}{section}
\begin{document}
\maketitle
\begin{abstract}
How long must an interval of consecutive spins be to support a jump that extracts energy from the infinite transverse Ising chain at inverse temperature \(\beta\)? The bond strength is one, the field is \(3/2\), and the excitation gap is one. For every fixed \(c>1/\log(3/2)\), the largest instantaneous energy decrease from one jump of norm at most one on at most \(\lceil c\beta\rceil\) consecutive spins has Arrhenius exponent one. A parity-even jump achieves \((1/e+o(1))e^{-\beta}/\beta\) by scattering a thermally occupied wavepacket towards the band minimum. An upper bound over arbitrary spin jumps has the same exponential scale. A separate Gaussian boundary-whitening argument shows that the drift on sufficiently short intervals is at least half the jump variance, hence positive for every nonscalar jump. The minimum cooling contact length is therefore of order \(\beta\). Neither its sharp coefficient nor the optimal algebraic prefactor for unrestricted cooling power is determined.
\end{abstract}

\section{What a local contact can extract}
Resetting a spin in a Gibbs state need not lower the energy: the interactions across the contact boundary also count. Consider the infinite chain
\begin{equation}\label{ham}
 H=-\sum_{j\in\mathbb Z}X_jX_{j+1}-\tfrac32\sum_{j\in\mathbb Z}Z_j .
\end{equation}
At inverse temperature two every nonscalar jump on two adjacent spins heats the chain, but a jump on three adjacent spins has drift about \(-0.06577\) (Section~\ref{controls}). How does the shortest such interval grow as the temperature falls? What power is available on intervals of length proportional to inverse temperature?

Let \(\omega_\beta\) be the infinite-chain thermal equilibrium state of \eqref{ham}. For an operator on a finite spin interval \(I\) put
\[
 q_\beta(L)=\omega_\beta(L^*[H,L]),\qquad
 \var_\beta(L)=\omega_\beta(L^*L)-|\omega_\beta(L)|^2 .
\]
Only the terms of \(H\) meeting \(I\) enter the commutator. A local channel's energy change always means this finite difference; no total thermal energy on the infinite line is subtracted. Denote by \(\ell_{\rm cool}(\beta)\) the least length of an interval admitting \(q_\beta(L)<0\), with value \(+\infty\) if no such interval exists. The power with a single-jump strength budget is
\[
 P_\beta(R)=\sup\big\{[-q_\beta(L)]_+:
        L\in\A_I,\ |I|\le R,\ \norm L\le1\big\}.
\]
Here \(|I|\) includes sites where the jump acts trivially, and \(\A_I\) is the \emph{full} spin matrix algebra, without Gaussian, parity or body-order restrictions. The norm budget fixes the strength. Write \(\kappa=\log(3/2)\).

\begin{theorem}[Cooling at a linear support budget]\label{main}
For every fixed \(c>1/\kappa\),
\begin{equation}\label{exponent}
 \lim_{\beta\to\infty}-\frac1\beta\log P_\beta(\lceil c\beta\rceil)=1 .
\end{equation}
For each \(0<\sigma<\kappa\) there are parity-even jumps with norm at most one and support on
\(R_\beta=\beta/\sigma+2\beta^{3/4}+O_\sigma(\log\beta)\) consecutive spins such that
\[
 -q_\beta(L_\beta)=\big(e^{-1}+o(1)\big)e^{-\beta}/\beta .
\]
For each fixed \(c>0\), the unrestricted upper bound on \(P_\beta(\lceil c\beta\rceil)\) is \(O_c(\beta^{3/2}e^{-\beta})\).
\end{theorem}

\begin{theorem}[Sign and activity on short contacts]\label{sign}
Using the full spin-block identity \eqref{N}--\eqref{M}, set
\[
 s_R=\frac{5}{8\pi^2}R^{-6}576^{-2R},\qquad
 B(R)=\log[2048(R+1)]+2\log(1/s_R).
\]
For \(\beta\ge B(R)\) and all \(L\in\A_I\), \(|I|=R\), one has
\(q_\beta(L)\ge\frac12\var_\beta(L)\). The simpler condition \(\beta\ge31R+14\) suffices.
In particular
\begin{equation}\label{length}
 \frac1{4\log576}\le\liminf_{\beta\to\infty}\frac{\ell_{\rm cool}(\beta)}{\beta}
 \le\limsup_{\beta\to\infty}\frac{\ell_{\rm cool}(\beta)}{\beta}
 \le\frac1{\log(3/2)} .
\end{equation}
\end{theorem}

The two proofs use different information about the same state. To bound the power, we resolve the energy of a single occupied quasiparticle to order \(1/\beta\), remove part of its kinetic energy and pay a quadratic vacuum-heating penalty for cutting the tails off the jump. For the upper bound we only need to compare local expectations with the vacuum. To prove \emph{exact} absence of cooling, closeness to the vacuum by itself is not enough: an approximate sign test can miss a negative direction of very small amplitude. Figure~\ref{fig:window} shows the resulting separation of support scales. We use the spectral gap in a weighted operator space, and estimate how that space changes with temperature. Its conditioning is governed by the most nearly pure \emph{single-particle} block mode rather than by the least eigenvalue of the many-body density matrix. Theorem~\ref{main} does not use the boundary-whitening identity, the folding of the sign test, or Theorem~\ref{sign}.

\begin{figure}[!b]
\centering
\includegraphics[width=.96\linewidth]{figures/contact-window.pdf}
\caption{Sufficient regimes at fixed \(c>0\) as \(\beta\to\infty\). Below the left mark, every nonscalar jump has positive drift, by the boundary-whitening argument. Above the right mark a strict spin contact can cool with Arrhenius exponent one. The marks are bounds, not measured thresholds; neither endpoint is decided.}
\label{fig:window}
\end{figure}

\paragraph{Relation to earlier work.}
Frey, Funo and Hotta \cite{frey} treated passivity under arbitrary local quantum operations, including low-temperature spin examples. Alhambra et al.\ \cite[Theorems 1 and 3]{alhambra} gave a necessary and sufficient matrix test for CP-local passivity and a thermodynamic-limit criterion under clustering and a gap--Schmidt-weight condition on a buffered region. We use the same energy-extraction criterion, but vary the support of the operation in \emph{one} infinite chain. Results about local dissipation on small systems \cite{znidaric} and optimization of a thermalizing generator on a specified contact \cite{tupkary} address related but distinct objectives. A negative drift at the target does not construct a local generator that thermalizes to that state.

The transfer mechanism has direct precedents. Zhao et al.\ \cite[Eq.~(10) and Sec.~3.3]{zhao} transferred particles between two bands using bilinear jumps and approximated the orbitals on a few sites. Lloyd et al.\ \cite[Eqs.~(49)--(52)]{lloyd} included number-preserving downhill scattering in a kinetic description of state preparation. Here the two packets belong to the same band. Our calculation concerns the exact thermal expectation of one strictly supported physical-spin jump and its comparison with \emph{all} such jumps. Likewise, the inverse-temperature-dependent radius of the quasi-local Gibbs sampler of Chen, Kastoryano and Gily\'en \cite{chen} does not impose a hard support cutoff on each jump. We make no assertion about its mixing time. The standard Ising diagonalization is due to Pfeuty \cite{pfeuty}. Operator-space Majoranas are familiar from third quantization \cite{prosen}; Gaussianity here describes the state, not the competing operations.
Bittel et al.\ \cite[Theorem~1, Eq.~(9)]{bittel} prove \(\norm{\rho-\rho'}_1\le\tfrac12\norm{\Gamma(\rho)-\Gamma(\rho')}_1\) in trace norm for possibly mixed fermionic Gaussian states on finitely many modes. With the thermal and ground block covariances, this gives another route to the power ceiling in Section~\ref{ceiling}.
The half-chain ground-state entanglement Hamiltonian for the disordered Ising chain has linearly growing field and bond coefficients \cite[Sec.~3, Eqs.~(7)--(11)]{peschelctm}, \cite[Sec.~3.2, Eq.~(38)]{eislerctm}. These corner-transfer-matrix weights also give a route to a finite-block exponential floor of the type used in Lemma~\ref{hankel}, where we instead estimate Hankel moments.

\section{Equilibrium drift and quasiparticle conventions}\label{setup}
Writing \(H_{\rm near}\) for the terms touching \(I\), stationarity gives \(\omega_\beta([H,C])=0\) for local \(C\). Thus \((L,M)\mapsto\omega_\beta(L^*[H,M])\) is Hermitian and annihilates the identity in either argument. The Heisenberg dissipator is
\[
 \mathcal D_L^*(A)=L^*AL-\tfrac12\{L^*L,A\},\qquad
 \omega_\beta(\mathcal D_L^*(H))=q_\beta(L).
\]
Both sides can be evaluated with \(H_{\rm near}\). For a trace-preserving channel supported on \(I\), \(\sum_a K_a^*K_a=\id\) gives the exact change \(\sum_a q_\beta(K_a)\). Conversely \(q_\beta(L)<0\) means the channel generated by \(\mathcal D_L\) lowers energy for all sufficiently small positive times. Consequently the definition of \(\ell_{\rm cool}\) also tests \emph{all} local channels. Only the numerical value of \(P_\beta\), not the sign criterion, uses the norm budget.

Write \(x_j,y_j\) for the Jordan--Wigner Majoranas (the Pauli \(X_j,Y_j\) with the product of \(Z\)'s to their left). On finite intervals this fixes an ordering. On the infinite line use the CAR algebra for calculations with fields; only its even interval subalgebra is identified with the corresponding even spin observables. Two odd fields with support in the same interval have no external string in their product. A lone odd field does not enjoy this identification.

With \(g=3/2\), the quadratic form of \(H\) is \(\ii x^TTy\), where \(T_{j l}=g\delta_{jl}-\delta_{j,l+1}\). For a convolution kernel we use \(T(k)=\sum_r T_r e^{-\ii kr}\); thus \(T(k)=g-e^{-\ii k}\). Define
\[
 E(k)=\sqrt{13-12\cos k},\quad h(k)=E(k),\quad a=2/3,\quad
 O(k)=\frac{g-e^{-\ii k}}{E(k)/2}
     =\sqrt{\frac{1-ae^{-\ii k}}{1-ae^{\ii k}}}.
\]
Here \(O(0)=1\) and \(O_{jl}=O_{j-l}=\int O(k)e^{\ii k(j-l)}\dd k/(2\pi)\).
In particular \((Oy)_j=\sum_l O_{j-l}y_l\) uses the inverse Fourier transform. The return map uses \(O^T\), not a second copy of \(O\). On the real line in momentum space \(|O(k)|=1\) and \(O(-k)=\overline{O(k)}\), so \(O\) is real orthogonal. The rotated Majoranas \(x,Oy\) yield canonical fields
\begin{equation}\label{fields}
 b_j=\tfrac12(x_j+\ii(Oy)_j),\qquad H=b^*hb+\mathrm{const},\qquad
 n=(1+e^{\beta h})^{-1}.
\end{equation}
Indeed inserting \(T=(h/2)O\) gives \eqref{fields} by anticommutation and symmetry of \(h\). The infinite-volume even ground state is the \(b\)-vacuum and the Gibbs state is gauge-invariant quasi-free with occupation \(n\). The spin ground state is unique in this paramagnetic regime \cite{pfeuty}. We check the gap bound for both spin parities in Section~\ref{floor}. Throughout \(\omega_\infty\) denotes this ground state, not the tracial state \(\omega_0\).

Use the probability measure \(\dd\mu(k)=\dd k/(2\pi)\) on \([-\pi,\pi]\). Two estimates will be useful. First \(d(k)=2-2\cos k\) obeys \(E^2=1+6d\), whence \(d\le E-1\le3d,\ 1\le E\le5\). Since \(d(k)\ge4k^2/\pi^2\),
\begin{equation}\label{n0}
 n_0=\omega_\beta(b_j^*b_j)=\int n(k)\dd\mu(k)
 \le\frac{\sqrt\pi}{4\sqrt\beta}e^{-\beta}.
\end{equation}
Second, the phase \(O\) is analytic in \(|\operatorname{Im}k|<\kappa\). On any closed smaller strip of width \(\sigma\) it is bounded by \(M_\sigma\), where
\begin{equation}\label{strip}
 M_\sigma=\sqrt{\frac{1+ae^\sigma}{1-ae^\sigma}},\qquad
 K_\sigma=\frac{M_\sigma}{e^\sigma-1},\qquad
 |O_r|\le M_\sigma e^{-\sigma |r|}.
\end{equation}
The last inequality is the contour-shift estimate for either Fourier direction.

\section{Power ceiling for arbitrary spin jumps}\label{ceiling}
The energy density is small above the vacuum, but directly taking a trace norm on the full spin interval need not give bounds uniform in its size. We compare on a slightly longer interval in the \emph{quasiparticle} basis, where the vacuum is a product. The comparison does not count Pauli monomials.

\begin{lemma}\label{compare}
If \(A\) is any even CAR observable supported on a physical interval \(I\) of \(s\) sites, \(m\) is a nonnegative integer and \(0<\sigma<\kappa\), then
\[
 |(\omega_\beta-\omega_\infty)(A)|\le
 \norm A\,[\,2(s+2m)n_0+4K_\sigma s e^{-\sigma m}\,] .
\]
\end{lemma}
\begin{proof}
Pad \(I\) by \(m\) sites on each side and call the resulting set of \(b\)-mode indices \(B\). The two Majoranas at such an index \(k\) are \(\xi_k=x_k\) and \(\zeta_k=\sum_jO_{kj}y_j\). For \(k\notin B\), \([A,\xi_k]=0\) since \(A\) is even, and
\[
 \norm{[A,\zeta_k]}\le2\norm A\Big(\sum_{j\in I}|O_{kj}|^2\Big)^{1/2}.
\]
Indeed the part of \(\zeta_k\) outside \(I\) commutes with \(A\) and a real linear combination of Majoranas has norm equal to its Euclidean coefficient norm.

For a Majorana \(\gamma\) write \(T_\gamma A=(A+\gamma A\gamma)/2\). These contractions commute, even if the Majoranas anticommute. On an even monomial in the new Majoranas, \(T_\gamma\) kills the monomial if it contains \(\gamma\), and otherwise fixes it. Thus the product over all exterior Majoranas is a contraction \(\mathbb E_B\) onto the even algebra in \(B\). On the infinite line this statement follows first for even polynomials with finite \(b\)-support and then by norm density; the old finite polynomials lie in this closure since the rotated coefficient sequences are square summable. Telescoping the contractions bounds the change by half the sum of their original commutator norms:
\[
 \norm{A-\mathbb E_B A}\le \norm A\sum_{k\notin B,j\in I}|O_{kj}|
 \le 2K_\sigma s e^{-\sigma m}\norm A .
\]
On \(B\) the vacuum restriction is the pure local vacuum. The thermal restriction commutes with its local number operator. In particular there is no vacuum--nonvacuum coherence. The trace norm of the difference is exactly twice the nonvacuum probability, at most \(2|B|n_0\) by the number expectation. Apply this to \(\mathbb E_B A\) and pay the approximation error once for each state.
\end{proof}

If \(L\) is arbitrary, \(A=L^*[H,L]\) need not be even, but parity-averaging \(A\) leaves both expectations unchanged. The even part is supported on at most \(R+2\) sites and has norm at most \(2\norm{H_{\rm near}}\norm L^2\le(5R+2)\norm L^2\), counting \(R\) fields and \(R+1\) bonds. Ground-state passivity gives \(q_\infty(L)\ge0\). Lemma~\ref{compare} therefore yields
\begin{equation}\label{ceq}
 P_\beta(R)\le (5R+2)\big[2(R+2+2m)n_0+4K_\sigma(R+2)e^{-\sigma m}\big].
\end{equation}
Taking \(m=\lceil(\beta+\frac12\log\beta)/\sigma\rceil\) and \(R=\lceil c\beta\rceil\) proves the upper bound in Theorem~\ref{main}. More generally any polynomial contact budget permits at most a polynomial times \(e^{-\beta}\). If every jump touches at most \(R\) consecutive spins and \(\sum_a\norm{L_a}^2\le J\), homogeneity gives \(\sum_a[-q_\beta(L_a)]_+\le J P_\beta(R)\). This bounds only the cooling contributions, not the magnitude of a positive heating drift.

\section{A one-gap scattering witness}\label{scattering}
One way to avoid the external string is to use two annihilators, but then both incoming modes must be occupied. There is another even operation: keep the particle, while reducing its energy. The transfer is small on the scale of the gap. For the ideal, not strictly local fields below, \([H,\cdot]\) denotes the free Heisenberg derivation. It acts on linear fields through the bounded one-particle \(h\) and extends to their products by the Leibniz rule. Let \(b(f)\) denote the annihilator associated with a unit vector \(f\). With \(F=b(f)\), \(G=b(u)\), the jump \(Q=F^*G\) has norm at most one.

\subsection{The ideal transfer and the energy selected by the bath}
For finite-rank \(A\), the commutator of \(b^*hb\) with \(b^*Ab\) is \(b^*[h,A]b\). Wick contraction gives
\[
 q_\beta(b^*Ab)=\Tr\big(n A^*(1-n)[h,A]\big),
\]
since the disconnected term contains \(\Tr(n[h,A])=0\). For \(A=|f\rangle\langle u|\) this is
\begin{equation}\label{scatter}
 q_\beta(Q)=\iint|\wh f(k)|^2|\wh u(p)|^2 n(p)(1-n(k))
             [E(k)-E(p)]\dd\mu(k)\dd\mu(p).
\end{equation}
This is an equilibrium four-point function, with no kinetic equation assumed. On downhill transitions put \(x=E(p)-1\). The magnitude of the energy weight times the occupation is at most \(xe^{-\beta(1+x)}\), maximized at \(x=1/\beta\). Since each spectral weight integrates to one,
\begin{equation}\label{restricted}
 [-q_\beta(Q)]_+\le e^{-\beta}/(e\beta).
\end{equation}
This estimate concerns normalized rank-one transfers only. In particular it is not the upper bound \eqref{ceq}.

We construct outgoing and incoming packets concentrated respectively at zero and one in units of \(\beta(E-1)\). Let \(\ell=\lceil\beta^{3/4}\rceil\), \(\beta\ge1\), and
\begin{align}
 f_j&=(\ell+1)^{-1/2}\cos\!\left(\frac{\pi j}{2\ell+2}\right)
                  \id_{\{|j|\le\ell\}}, \nonumber\\
 u_j&=\frac{f_j\sin(k_\beta j)}{\big(\sum_r f_r^2\sin^2(k_\beta r)\big)^{1/2}},
 \qquad E(k_\beta)=1+\beta^{-1},\quad 0<k_\beta<\pi .\label{packet}
\end{align}
The even and odd envelopes in Figure~\ref{fig:support}(a) are normalized and mutually orthogonal by parity. To control their energy width, let \(S\) be lattice shift and \(D=2-S-S^*\), with symbol \(d\). On its support \(Df=\lambda f\) for \(\lambda=2-2\cos(\pi/(2\ell+2))\). Hence
\begin{equation}\label{packet1}
 \beta\langle f,(h-1)f\rangle\le3\beta\lambda=O(\beta\ell^{-2})=o(1).
\end{equation}
There are two further entries of \(Df\), on the sites just outside the support. Both have magnitude \(f_\ell=O(\ell^{-3/2})\). Thus \(\norm{Df}_2=O(\ell^{-3/2})\). By \(|2\sin k|^2\le4d(k)\), \(\norm{(S-S^*)f}_2\le2\sqrt\lambda\). Conjugating \(D\) by either modulation \(e^{\pm\ii k_\beta j}\), and subtracting \(d(k_\beta)\), gives a combination of \(\cos(k_\beta)D\) and \(\pm\ii\sin(k_\beta)(S-S^*)\). The residual norm on \(f\) is \(O(\ell^{-3/2}+k_\beta/\ell)\). The normalization in \eqref{packet} tends to \(1/\sqrt 2\), since summation by parts bounds \(|\sum f_j^2e^{2\ii k_\beta j}|\) by \(O((\ell|\sin k_\beta|)^{-1})\) (the total variation of \(f^2\) is \(2/(\ell+1)\)). Finally \(h-E(k_\beta)=6(D-d(k_\beta))/(h+E(k_\beta))\) and \(k_\beta\sim(3\beta)^{-1/2}\). We have proved
\begin{equation}\label{packet2}
 \norm{[\beta(h-1)-1]u}_2=O(\beta^{-1/8}+\beta^{-1/4})=o(1).
\end{equation}

For \(z=f,u\) put \(n_z=\langle z,nz\rangle\); let \(d_f=\langle f,(h-1)(1-n)f\rangle\) and \(D_u=\langle u,(h-1)nu\rangle\). Equation~\eqref{scatter} becomes
\[
 q_\beta(Q)=n_u d_f-(1-n_f)D_u .
\]
For \(x=\beta(h-1)\), the spectral multipliers \(e^\beta n\) and \(x e^\beta n\) differ uniformly from \(e^{-x}\) and \(xe^{-x}\) by \(O(e^{-\beta})\). The latter functions are bounded and Lipschitz on the positive half-line. By \eqref{packet2}, their averages in \(u\) converge to their values at one. Thus \(e^\beta n_u\to e^{-1}\) and \(\beta e^\beta D_u\to e^{-1}\). Since \(n_f\le e^{-\beta}\) and \(\beta d_f=o(1)\) by \eqref{packet1}, the ideal transfer attains \eqref{restricted} asymptotically.

\begin{figure}[tbp]
\centering
\includegraphics[width=.97\linewidth]{figures/packet-support.pdf}
\caption{Wavepacket seeds and the spin interval. (a) Signed amplitudes from \eqref{packet} at \(\beta=20\), \(\ell=10\). Each mark is one lattice site, not a thermal population. (b) Schematic, not to scale. The central sites carry both seeds in the quasiparticle basis; the rotated physical \(y\) fields have tails. Cutting those fields off after \(m\) additional sites on each side makes their even product a strict spin operation on \(J\).}
\label{fig:support}
\end{figure}

\subsection{Truncating in physical spins}
The ideal transfer does not have strict support. Keep both packets' \(x\) coefficients, and keep their \(y\) coefficients from \eqref{fields} only in \(J=[-\ell-m,\ell+m]\). Write \(F_m,G_m\) for the truncated fields. Their product \(L^{\rm raw}=F_m^*G_m\) is even, so that the two Jordan--Wigner strings to the left of \(J\) cancel; any strings \emph{within} \(J\) remain part of the operation.

For a linear field \(Z=b(v)+b^*(w)\), use \(w_1(Z)=\norm v_2+\norm w_2\). It bounds the operator norm, is unchanged by adjunction, and \(w_1([H,Z])\le5w_1(Z)\). For a single seed \(b_j\), the discarded real \(y\) coefficients have \(\ell^1\) norm at most \(2K_\sigma e^{-\sigma m}\) before the factor \(1/2\). Reexpressing a \(y\) field in the \(b,b^*\) basis uses an orthogonal map on its coefficients. Summing the tails of the packet seeds and using \(\norm f_1,\norm u_1\le\sqrt{2\ell+1}\) gives
\[
 w_1(F_m-F),\ w_1(G_m-G)\le \epsilon_m:=2K_\sigma\sqrt{2\ell+1}e^{-\sigma m}.
\]

\begin{lemma}\label{leak}
If \(\epsilon_m\le1\), then
\[
 |q_\beta(L^{\rm raw})-q_\beta(Q)|\le40\epsilon_m^2+900e^{-\beta}\epsilon_m .
\]
\end{lemma}
\begin{proof}
The vacuum vector is killed by \(G\). Consequently \(\norm{L^{\rm raw}\Omega}\le(1+\epsilon_m)\epsilon_m\). This vector has only zero- and two-particle components, so its energy above the vacuum is between zero and \(10(1+\epsilon_m)^2\epsilon_m^2\). This is the zero-temperature drift difference. It is quadratic, not linear, in the tail.

For two linear fields each difference of a thermal and a vacuum contraction is bounded by \(e^{-\beta}w_1(Z_1)w_1(Z_2)\), by \(\norm n\le e^{-\beta}\). Either contraction itself is bounded by the same product without \(e^{-\beta}\). Subtract Wick's two four-field expectations and telescope each of the three products of two contractions. The bound is \(6e^{-\beta}\prod_{i=1}^4w_1(Z_i)\). Each drift expands into two quartic expectations, with one field commuted with \(H\). In their difference, every noncancelling term has at least one tail. The total product weight, including both commutator costs, is at most \(10[(1+\epsilon_m)^4-1]\le150\epsilon_m\). This bounds the thermal-minus-vacuum part of the drift difference as asserted.
\end{proof}

Take
\[
 m=\max\!\left\{0,\left\lceil
 \frac{\beta/2+2\log\beta+\log(2K_\sigma\sqrt{2\ell+1})}{\sigma}
 \right\rceil\right\},\qquad L_\beta=(1+\epsilon_m)^{-2}F_m^*G_m.
\]
Then \(\epsilon_m\le\beta^{-2}e^{-\beta/2}\), \(\norm{L_\beta}\le1\), and the drift error is \(o(e^{-\beta}/\beta)\). The normalization tends to one and \(|J|=2\ell+2m+1\) has the asserted expansion. To finish Theorem~\ref{main}, fix \(c>1/\kappa\) \emph{first}, then choose \(1/c<\sigma<\kappa\). For large \(\beta\) the constructed interval fits, and the witness lower bound and \eqref{ceq} squeeze the exponential rate. The same order of limits gives the last inequality of \eqref{length}. The restricted optimum \(1/e\) in \eqref{restricted} does not settle the polynomial gap to the unrestricted upper bound.

\subsection{Comparison with removing a pair}
There is also an explicit, less efficient cooling contact valid for every \(\beta\ge1\). It makes clear why the evenness constraint alone does not fix an activation exponent. For \(Q_2=b_0b_1\), Wick's rule gives
\[
 q_\beta(Q_2)=-\iint(E(k)+E(p))n(k)n(p)[1-\cos(k-p)]\dd\mu(k)\dd\mu(p).
\]
Indeed the occupation determinant for the two sites is
\(\omega_\beta(Q_2^*Q_2)=n_0^2-n_1^2\), \(n_1=\int n(k)\cos k\dd\mu(k)\); commuting \(H\) through both annihilators inserts the indicated energy sum. Set \(t=\beta^{-1/2}\). On \([-t,t]^2\) one has \(E(k)\le1+3k^2\), \(n(k)\ge e^{-\beta-3}/2\), \(1-\cos(k-p)\ge2(k-p)^2/\pi^2\), and \(\iint(k-p)^2\dd k\dd p=8t^4/3\). Therefore
\[
 q_\beta(Q_2)\le-c_*\beta^{-2}e^{-2\beta},\qquad c_*=\frac{2e^{-6}}{3\pi^4}.
\]
Truncate both fields to \([-m,m+1]\) as above to obtain the even spin jump \(L_m\). Each single-field tail has operator norm at most \(\eta=K_\sigma e^{-\sigma m}\), from the real Majorana norm and \eqref{strip}. Its commutator with \(H\) has norm at most \(5\eta\): it is proportional to a real linear field transformed by the bounded one-particle Majorana generator. The ideal annihilators and their commutators have norms at most one and five respectively. Expanding the product and its commutator gives \(\norm{L_m-Q_2}\le d=2\eta+\eta^2\), \(\norm{[H,L_m-Q_2]}\le10d\). The drift error is at most \(10d(2+d)\le150\eta\) for \(\eta\le1\). In particular
\[
 m=\left\lceil\frac{2\beta+2\log\beta+\log(300K_\sigma/c_*)}{\sigma}\right\rceil
 \quad\Longrightarrow\quad q_\beta(L_m)\le-\tfrac12c_*\beta^{-2}e^{-2\beta}.
\]
This sign witness is unnormalized and its contact is \(2m+2\). It is the scattering construction, not pair removal, that gives the one-gap power theorem.

\section{An exact sign test on the block}\label{whiten}
Closeness to the vacuum bounds \emph{how negative} a drift can be. To exclude a negative direction altogether, we identify the inner product in which the zero-temperature drift has a uniform spectral gap. We specify the Gaussian boundary identity used for this step; replacing it by a test only on quadratic trial jumps would not suffice.

Index the \(2R\) Majoranas defined with prefixes \emph{inside} the interval by \(a_0,\ldots,a_{2R-1}\) in \(x,y\) order. Here \(a\) in matrix products means the column of fields. Set \(P=\prod_{j\in I} Z_j\), and let \(\Gamma_{ij}=\omega(\ii a_i a_j)\) off the diagonal, zero on it. In the parity-invariant state the block density \(\rho\) is Gaussian, since the outside prefixes cancel from all even products and odd moments vanish. Write \(C=\ii\Gamma\) and assume \(\norm C<1\); this holds at finite temperature and will be shown for the ground block. Let \(r_L,r_R\) be covariance rows in the order \(\Gamma_{\rm exterior,block}\), from the exterior left \(y\) and right \(x\) fields respectively. Each row and its block fields use a \emph{common} prefix on the enlarged interval. The internal Hamiltonian is \(H_I=(\ii/4)a^T A a\), with \(A_{2j,2j+1}=2g\), \(A_{2j+1,2j+2}=2\), and antisymmetric partners for indices inside the block.

\paragraph{Boundary-whitening identity.}
Equip matrices with the Hilbert--Schmidt inner product and vectorize by \(|i\rangle\langle j|\mapsto |i\rangle\otimes|j\rangle\). Let \(V=L\rho^{1/2}\), \(S_L=X_{\min I},S_R=X_{\max I}\). Then
\begin{equation}\label{N}
 q(L)=\langle V,NV\rangle,\qquad
 N=H_I\otimes\id-\id\otimes M^T-\sum_{\nu=L,R}S_\nu\otimes Y_\nu^T .
\end{equation}
Transposes refer to this vectorization, not Hilbert space adjoints. The explicit conditional matrices are
\begin{align}
 D&=(\id-C^2)^{-1/2},\qquad U=(\id+C)D,\qquad v_\nu=-r_\nu D,\nonumber\\
 Y_L&=v_L a,\quad Y_R=\ii(v_R a)P,\qquad
 u_L=e_0^TU,\quad u_R=e_{2R-1}^TU,\label{Y}\\
 M&=m_0\id+\tfrac{\ii}{4}a^TA_Ma,\qquad
 m_0=-u_Lv_L^T+u_Rv_R^T,\nonumber\\
 A_M&=U^TAU+2\ii(u_L^Tv_L-v_L^Tu_L)
              -2\ii(u_R^Tv_R-v_R^Tu_R).\label{M}
\end{align}
These formulas act on all input matrices \(V\). We recall the algebra and sign conventions behind the identity.

Restrict the state to the interval and its two neighbors, with density \(\rho_{\rm ext}\).
For the exterior spin at each boundary define
\[
 W_\nu=\Tr_{\rm out}(X_{\rm outside,\nu}\rho_{\rm ext}),\qquad
 Y_\nu=\rho^{-1/2}W_\nu\rho^{-1/2}.
\]
Cyclicity of the local trace gives \eqref{N} with
\[
 M=\rho^{-1/2}(H_I\rho-S_LW_L-S_RW_R)\rho^{-1/2}.
\]
Terms entirely outside commute with \(L\). Indeed the partial trace of \([H_{\rm near},\rho_{\rm ext}]\) over the neighbors is zero by stationarity on every block observable. Thus \(H_I\rho-\sum_\nu S_\nu W_\nu=\rho H_I-\sum_\nu W_\nu S_\nu\), which proves that \(M\) is Hermitian. In particular the quadratic coefficient matrix of \(M\) is real antisymmetric.

Two Gaussian rules give \eqref{Y}. In coordinates in which the real covariance splits into \(2\times2\) blocks, the density is a product of single-mode densities. For a block with \(\Gamma_{12}=\gamma\), take \(a_1=X,a_2=Y\), so the local factor is \((\id-\gamma Z)/2\). Multiplication of the diagonal square roots gives
\[
 \rho^{-1/2}a\,\rho^{1/2}=U a,\qquad
 [\Tr(\rho^{1/2}a_i\rho^{1/2}a_j)]_{ij}=(\id-C^2)^{1/2}.
\]
The product rules extend these formulas to all modes, then orthogonal covariance rotation restores the stated coordinates. For a local odd word \(B=a_{i_1}\cdots a_{i_{2p+1}}\), the moments of \(\rho^{1/2}(v a)\rho^{1/2}\) tested on \(B\) expand by Wick pairing the first field with each member of \(B\). The cross contractions are the entries of \(v(\id-C^2)^{1/2}\); contractions internal to \(B\) are its ordinary covariances. This follows by replacing the first field under the trace by \(\rho^{-1/2}(v a)\rho^{1/2}\) in a Gaussian expectation.

For the left boundary test \(\omega(X_{\rm outside,L} B)\), the odd number of missing prefixes gives the product of \(-\ii\) times the exterior \(y\) with the enlarged-interval word. Its first contractions are \(-r_L\). Thus \(v_L=-r_L D\). For the right boundary, start the prefix at the block left end and test on \(P B\). The product \(X_{\rm outside,R}P\) is the exterior \(x\) Majorana, whose contractions with the block fields are \(-\ii r_R\). Since \(\rho\) commutes with \(P\), the operator \(\ii(v_Ra)P\) has these first contractions on the tests \(P B\). These tests span the odd part and even tests vanish by parity. Finally \(S_L=a_0,\ S_R=-\ii a_{2R-1}P\); insert their modular transforms and the two \(Y\)'s into \(M\). Expanding \((u a)(v a)=uv^T+\frac12a^T(u^Tv-v^Tu)a\) gives \eqref{M}. The relative right-boundary sign and its parity factor are needed, even though \(\omega\) itself is parity-invariant.

\paragraph{Folding and the exact zero.}
The identity direction \(\Omega_\rho=|\rho^{1/2}\rangle\) is normalized and exactly \(N\Omega_\rho=0\) by polarization of stationarity. Its orthogonal complement measures precisely \(\var_\omega(L)\). One can also use \eqref{N} as a polynomial-size spectral test. Order the doubled spins with the output forward and the input backward, and put a Jordan--Wigner string in this doubled order. The internal quadratic terms stay quadratic under reflection and transposition: a bilinear is an \(X/Y\) word with the intervening \(Z\)'s (or a single \(Z\)). The \(S_R\otimes Y_R^T\) words run from the output edge at the middle seam to an input site: the input factor \(a_jP\) has precisely the required suffix \(Z\)'s. They too are bilinears. The \(S_L\otimes Y_L^T\) words use the other seam, hence their \(Z\) string is complementary to that of a bilinear along the displayed order. Multiplication by total doubled parity \(\Pi\) interchanges these strings, adjusting only the endpoint Pauli factors and phases. Thus in each sector \(\Pi=s=\pm1\), \(N\) equals \(\alpha\id+(\ii/4)\gamma^T B_s\gamma\) restricted to that sector, with \(B_s\) real antisymmetric of size \(4R\). Its entries are the coefficients of these bilinears from \eqref{N}. If \(\varepsilon_j\) are its \(2R\) nonnegative single-particle energies, then in the orientation \(\Pi=\prod_j(-\ii\gamma_{2j}\gamma_{2j+1})\) the sector minimum is
\[
 \alpha-\tfrac12\sum_j\varepsilon_j+
 \id_{\{\operatorname{sgn}\operatorname{Pf}(B_s)\ne s\}}\min_j\varepsilon_j.
\]
Orthogonal normal form fixes the parity of the unconstrained vacuum by the Pfaffian sign. If the parity is wrong one mode of least energy is occupied; if a zero mode is present the cost vanishes. Nonnegativity of the two sector minima tests the full spin algebra; strict positivity on the whole doubled space is impossible because of the identity zero. The quantitative argument below uses the whitening formula, not eigenvalue fits from this diagonalization.

\section{Short contacts: a single-particle floor}\label{floor}
Let \(\Gamma_A^\infty\) be the ground-state covariance on a block. The difficulty in perturbing \eqref{N} is the inverse square root \(D\). Bounding it through the smallest many-body Schmidt weight would multiply the costs of many nearly pure modes. We instead estimate the leakage of a single block mode through one boundary.

\begin{lemma}\label{hankel}
In the ground state \(1-\norm{\ii\Gamma_A^\infty}\ge s_R\).
\end{lemma}
\begin{proof}
Let \(a_*=2/3\) and \(h_0(z)=-\sqrt{(1-a_*/z)/(1-a_*z)}\), negative at \(z=1\), with Fourier coefficients \(c_j=\int h_0(e^{\ii k})e^{-\ii jk}\dd\mu(k)\). These are the coefficients of the off-diagonal covariance; physical row \(j-l\) uses the inverse transform. Exchanging the two Fourier directions exchanges the following two blocks. For \(n\ge1\),
\begin{align}
 c_{-n}&=\frac1\pi\int_0^{a_*}x^{n-1}
              \sqrt{\frac{a_*-x}{x(1-a_*x)}}\dd x,\nonumber\\
 -c_n&=\frac1\pi\int_0^{a_*}x^{n-1}
              \sqrt{\frac{x(1-a_*x)}{a_*-x}}\dd x .\label{moments}
\end{align}
For the first formula write the integral as the contour of \(z^{n-1}h_0(z)/(2\pi\ii)\) and shrink to \([0,a_*]\). The two boundary values of the radical are opposite imaginary values with the displayed modulus. For the second first invert \(z\), thus replacing the radical by its reciprocal and reversing its jump. The endpoint arcs vanish (the worst singularity is inverse square root).

For \(i,j=0,\ldots,R-1\), the Hankel matrices \(H_-=(c_{-(i+j+1)})\) and \(H_+=(-c_{i+j+1})\) are positive moment matrices. On \(0<x\le b=a_*/2=1/3\), each square-root weight in \eqref{moments} is at least \(t x\), \(t=\sqrt{1-a_*^2}/a_*=\sqrt5/2\). For the first its square is at least \(b/x\ge1\); for the second it is at least \(x(1-a_*^2)/a_*\ge t^2x^2\). Thus with \(D_b=\operatorname{diag}(1,b,\ldots,b^{R-1})\) and \(J_{ij}=1/(i+j+2)\),
\[
 H_\pm\succeq(tb^2/\pi)D_b J D_b,\qquad
 (J^{-1})_{ij}=\frac{(-1)^{i+j}A_i A_j}{i+j+2},\qquad
 A_i=\frac{(R+i+1)!}{(i+1)!\,i!\,(R-1-i)!}.
\]
The inverse follows by the Cauchy matrix formula, with abscissae \(i+1,j+1\). Explicitly \(A_i=(R+i+1)\binom{R+i}{i}\binom{R}{i+1}\le R\,8^R\), since \(R+i\le2R-1\). A row sum bounds \(\norm{J^{-1}}\le R^3 64^R\), hence
\[
 H_\pm\succeq m_R\id,\qquad m_R=\frac{\sqrt5}{2\pi}R^{-3}576^{-R}.
\]
Purity of the full Majorana covariance gives \(\Gamma^2=-\id\), so
\(\id+(\Gamma_A^\infty)^2=\Gamma_{A,A^c}\Gamma_{A,A^c}^T\).
Retain only the \(R\) exterior sites immediately to the left. Ordering first by Majorana species, reversing the order on these exterior sites and using translation invariance gives the two off-diagonal Hankel blocks above, up to signs and interchange. Each has least singular value at least \(m_R\). Thus \(1-\norm{\ii\Gamma_A^\infty}^2\ge m_R^2\). Dividing by \(1+\norm{\ii\Gamma_A^\infty}\le2\) proves the lemma. In particular the finite ground block is faithful.
\end{proof}

\begin{proof}[Proof of the activity bound in Theorem~\ref{sign}]
Write \(s=1-\norm{C_\infty}\) on the block, \(\delta=2e^{-\beta}\). In Fourier space the ground symbol is multiplied by \(\tanh(\beta E/2)\), so \(\norm{\Gamma_\beta-\Gamma_\infty}\le\delta\) on the full one-particle space. The same is true after compression or selection of a boundary row. If \(\delta\le s/2\), both covariance arguments in \eqref{Y} have norm at most \(1-s/2\), with \(\id-C^2\succeq(s/2)\id\). For \(A,B\succeq m\id\) the resolvent integral for the inverse square root, subtracting integrands, gives
\(\norm{A^{-1/2}-B^{-1/2}}\le\norm{A-B}/(2m^{3/2})\). As \(\norm{\Delta C^2}\le2\delta\), substitution into \eqref{Y} gives the following upper bounds:
\[
\begin{array}{c|ccc}
 &D&U&v_\nu\\ \hline
\text{norm at either endpoint}&\sqrt2\,s^{-1/2}&3s^{-1/2}&2s^{-1/2}\\
\text{norm of difference}&3\delta s^{-3/2}&8\delta s^{-3/2}&5\delta s^{-3/2}
\end{array}
\]
Each underlying exterior covariance row has norm at most one. The row \(u_\nu\) obeys the \(U\) bounds. Expanding products in \eqref{M} and using \(\norm A\le5\), the change of \(U^TAU\) is at most \(240\delta/s^2\); each boundary wedge contributes at most \(4(8\cdot2+3\cdot5)\delta/s^2=124\delta/s^2\). The scalar difference is at most \(62\delta/s^2\). The two conditional boundary fields together change by at most \(10\delta/s^{3/2}\) since each \(v_\nu\) is real. Orthogonal normal form gives \(\norm{(\ii/4)a^T F a}\le(R/2)\norm F\) for real antisymmetric \(F\) of size \(2R\). We obtain
\begin{equation}\label{pertN}
 \norm{N_\beta-N_\infty}\le(244R+72)\delta/s^2\le512(R+1)\delta/s^2 .
\end{equation}

The spin gap bound used here is not just a bound in the even CAR algebra. On an open chain the Jordan--Wigner transformation acts on the entire spin Hilbert space. The single-particle energies are twice the singular values of \(T=g\id-S\), where the truncated shift satisfies \(\norm S\le1\). Thus each energy is at least \(2(g-1)=1\). The ground state is nondegenerate, so the energy of the component of \(L\Omega\) perpendicular to the vacuum is at least its squared norm, for \emph{any} spin matrix \(L\). Take expanding open chains with the contact in the bulk. Their local ground-state limits are the unique paramagnetic ground state, and both \(L^*[H,L]\) and the moments in its variance are local. This yields \(q_\infty(L)\ge\var_\infty(L)\). Faithfulness of \(\rho_\infty\) makes \(L\mapsto V\) onto. Thus the second least eigenvalue of \(N_\infty\) is at least one. If \(\beta\ge B(R)\), Lemma~\ref{hankel} gives \(\delta\le s_R^2/[1024(R+1)]\le s/2\) and \eqref{pertN} is at most \(1/2\). By the min--max principle the second least eigenvalue of \(N_\beta\) is at least \(1/2\). There is already an \emph{exact} zero at \(\Omega_{\rho_\beta}\). Hence no negative eigenvalue can precede it and all directions orthogonal to this \emph{temperature-dependent} vector have energy at least \(1/2\). Undoing the change of variables proves the variance bound.

Finally \(B(R)=4R\log576+12\log R+\log(R+1)+\log2048+2\log(8\pi^2/5)\). The inequalities \(\log(R+1)\le\log 2+\log R\) and \(\log R\le R/e\) give \(B(R)<31R+14\). For any \(d<1/(4\log576)\), \(B(\lfloor d\beta\rfloor)\le\beta\) eventually. Embedding shorter contacts proves the first inequality of \eqref{length}; the last follows from Theorem~\ref{main}.
\end{proof}

\paragraph{Terminal boundary and stationarity.}
For fixed \(R\), let \(\beta_R^{\rm last}\) be the supremum of inverse temperatures at which some \(R\)-site jump cools. At \(\beta=0\) a single-spin jump into the \(Z=+1\) state, \(L=(X+\ii Y)/2\), has negative field drift and vanishing bond expectation. Eventual strict positivity on the nonscalar quotient makes the active set bounded. Since scalar cross terms vanish, minimize the form on the unit Hilbert--Schmidt sphere of traceless matrices. The minimum is continuous in \(\beta\) (the block covariances and hence all matrix entries are continuous). It is zero at the last active boundary, not necessarily strictly positive everywhere thereafter. This does not establish monotonicity prior to that boundary. For any fixed \(c>1/\kappa\), the witness at \(\beta=R/c\) fits eventually (choose \(1/c<\sigma<\kappa\)); beyond \(B(R)\) no contact cools. In particular
\[
 \kappa\le\liminf_{R\to\infty}\frac{\beta_R^{\rm last}}R
 \le\limsup_{R\to\infty}\frac{\beta_R^{\rm last}}R\le4\log576 .
\]
For a translation-invariant generator, take translates of local jump types \(L_a\) anchored once per site, with \(\sum_a\norm{L_a}^2<\infty\) and supports uniformly bounded by a length satisfying the activity bound. Summing the local energy terms touched by each jump gives the energy-density drift \(\sum_a q_\beta(L_a)\ge\tfrac12\sum_a\var_\beta(L_a)\); the sums converge absolutely by the support bound. A translation sum of a bounded finite-range Hamiltonian density \(K\) contributes zero, since \(\omega_\beta([H,K])=0\). This rules out exact stationarity with positive such activity under those restrictions, without detailed balance. It does not quantify distance from an arbitrary stationary state. A negative energy direction above the obstruction need not be part of any Gibbs sampler.

\section{Small contacts and numerical controls}\label{controls}
The case \(\beta=2\) illustrates the quantifier over all spin operations without any large-\(\beta\) estimate. In the traceless two-spin Pauli basis the drift is a \(15\times15\) Hermitian matrix \(Q\). The finite certificate uses a rational Hermitian matrix \(Q_*\) with denominator \(10^{12}\). Its exact \(LDL^*\) pivots after subtracting \(0.01\id\) are all positive. The recorded interval quadrature bounds the error in each real and imaginary entry by \(4.885\times10^{-13}\), so \(\norm{Q-Q_*}\le15\sqrt2(4.885\times10^{-13})\). The identity direction and its cross terms vanish exactly. Thus
\[
 q_2\Big(c\id+\sum_{P\ne II}l_P P\Big)>0.00999999998\sum_{P\ne II}|l_P|^2
\]
for nonzero nonscalar part, where the subscript here denotes \(\beta=2\). The scalar case has zero drift. On three consecutive spins take
\[
 L=-\tfrac25(XII+IIX)-\tfrac{11}{12}(IXZ+ZXI)
       -\ii(IYZ+ZYI)+\tfrac13(XZZ+ZZX).
\]
The finite certificate places \(q_2(L)\) between \(-0.065768487678\) and \(-0.065768487677\). Both finite certificates use the infinite-chain Fourier covariance, 512 quadrature nodes and an analytic strip error bound; the weaker bounds reported here leave room for rounding. The interval enclosures are taken as recorded; the exact rational pivots were recomputed. The agreement of floating-point traces below is not a new interval quadrature. Direct spin traces independently give \(0.0138666068474\) for the least nonscalar two-site eigenvalue and \(-0.0657684876778\) for the three-site drift. Thus the signs give \(\ell_{\rm cool}(2)=3\). More explicitly \(\norm L\le5.3\), \(\norm{H_{\rm near}}\le8.5\), and the norm-contractive Heisenberg semigroup bounds the second derivative of its energy by \(4\norm L^4\norm{H_{\rm near}}\). At time \(10^{-6}\) the energy decrease exceeds \(5.2\times10^{-8}\).

A further check of the folding convention compares full spin matrices and the two sector spectra at block sizes two through four. In the stored comparisons the largest relative matrix error is below \(6\times10^{-14}\). 

\noindent\begin{minipage}{\linewidth}
At larger sizes the following are numerical \emph{odd-sector zero crossings}, not certified terminal thresholds.
\[
\begin{array}{c|rrrrrr}
 R&2&4&8&12&16&24\\ \hline
 \beta\ (\text{crossing})&1.43738&5.70105&15.65455&25.91921&36.27809&57.11426
\end{array}
\]
\end{minipage}\par\smallskip
\noindent At the last tabulated crossing the single-particle gap from unit covariance norm is \(1-\norm{C_\beta}\simeq 3.5\times10^{-41}\), where \(C_\beta=\ii\Gamma_A^\beta\). This is not the least eigenvalue of \(\id-C_\beta^2\) or of the block density matrix. At this distance from one the covariance norm rounds to one in double precision. Neither uniqueness nor an extrapolated slope follows from these values.

Figure~\ref{fig:drift} separates the ideal transfer from strict spin contacts. For the ideal transfer the integrand is scaled by \(e^\beta\) \emph{before} quadrature. The approach to \(1/e\) is slow: at \(\beta=100\) the scaled cooling is only \(0.07243\), and at \(10^5\) it is \(0.34370\). Neither value is a simulation of a strictly supported jump. The limit in Theorem~\ref{main} follows from the estimates, not an extrapolation of these numbers.

\begin{figure}[H]
\centering
\includegraphics[width=\linewidth]{figures/scaled-drift.pdf}
\caption{Positive signed values mean cooling. (a) Ideal normalized rank-one transfers; the dashed line is their analytic ceiling \(1/e\), not a bound for arbitrary jumps. (b) Strict trial jumps divided by a numerical upper bound for their norm. At each \(\beta=2,5,10,20,40\), squares use \(m=\lceil a_\beta\rceil\) and circles use \(m=\lceil a_\beta+3\log\beta+10\rceil\), where \(a_\beta=\beta/(2\kappa)\). The diamond is a separate high-precision check at \(\beta=60,m=97\). The panels have different scales; these trial paddings are not the theorem's sufficient choice.}
\label{fig:drift}
\end{figure}

For strict contacts, the number-conserving, pair-creation and pair-annihilation pieces can be evaluated separately; summing large cancelling vacuum contractions obscures very small drifts. Four small finite-contact comparisons against direct physical-spin traces agree within \(10^{-14}\). Dense Fock-space comparisons also check the charge decomposition (18 cases), thermal tail estimates (18 examples), and exterior Majorana averaging (three examples with nonquadratic even observables). An initial Fourier orientation gave discrepant traces; using \eqref{fields} with the inverse coefficient for \(O_{j-l}\) and its transpose for the reverse change of basis removes the discrepancy. In a separate physical-Majorana Wick calculation at \(\beta=60,\ \ell=22,\ m=97\), the 239-site \emph{raw} jump gives
\[
 q_{60}(L^{\rm raw})\simeq-6.8884636143637792\times10^{-30}.
\]
Here the ground coefficients are evaluated by hypergeometric functions and the thermal corrections by periodic quadrature. Calculations with 2048 nodes at 80 decimal digits and with 4096 at 100 digits agree beyond 45 significant digits. The scaled power after division by a numerical field-product norm bound squared is about \(0.04720\). The padding here is an example, not the sufficient choice used in Lemma~\ref{leak}. These numerical controls check signs, conventions and selected values; they neither certify errors for all momenta nor formally verify the theorems.

\section{Limits of the conclusion}
There are two unresolved intervals of scales. Between \(1/(4\log576)\) and \(1/\log(3/2)\) times \(\beta\) we do not know the first contact that cools. Even beyond the constructive bound we leave a polynomial gap between the power attained and the ceiling for arbitrary jumps. The ideal jump moves a quasiparticle downhill by energy of order \(1/\beta\); it does not remove its gap energy. Truncation introduces small number-changing amplitudes, which were bounded for a single drift evaluation. No claim about repeated cooling, finite-time synthesis of the jump, preparation costs or a primitive thermal sampler follows. The comparison is on the infinite line at fixed field \(3/2\), not a uniform finite-size theorem or a stability theorem for genuinely interacting chains.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations, literature analysis, critique, figures, and numerical validation. The models for the initial investigation and its first extension were not recorded. The second extension identifies Codex (GPT-6 family), without an exact variant. Astra 6.2 assisted with manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}